\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One rank-one curve over the cyclotomic tower at three},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries One rank-one curve over the cyclotomic tower at three}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The curve \(y^2=x^3-36x\) has rank one over every finite
layer of the full cyclotomic tower at three and over finite
subfields of a family of quadratic extensions of its real tower.
A two-descent reduces the real-layer calculation to rational
square classes using the unique dyadic place.
The quadratic twists have rank zero by the same calculation.
We obtain a four-witness definition of rational tuples in
subrings of the localised integer rings.
Using a five-witness representation derived from the Sun--Xie
preprint gives an eight-witness representation of computably
enumerable sets, with larger bounds from the published source.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The representation theorem of Davis, Putnam, Robinson
and Matiyasevich~\cite{DPR,Mat} identifies the computably
enumerable sets with those that have Diophantine
representations over the integers. Koymans and
Pagano~\cite{KP22} use rank stability of elliptic curves
in proving undecidability for infinite rings finitely
generated over \(\Z\). We need a single positive rank
calculation that works through an entire infinite tower.
For the witness counts we distinguish the published source
of Sun~\cite{Sun21} from the stronger input of Sun and
Xie~\cite{SX}.

The transfer in~\cite[\S451]{Full56} first descended
to the real tower. Here the elliptic curve over the real
field and its quadratic twist can be treated together.
We use the same curve in every layer. The transfer
of~\cite[\S431]{Full56} uses two good reduction primes
to pass from equality of ranks to rational coordinates.
The height estimate of~\cite[\S451]{Full56} will be used
without an upper bound on the degree.

\begin{definition}
Put \(E_n:y^2=x^3-n^2x\). Let \(L_\infty\) be the union
of the maximal real subfields of \(\Q(\zeta_{3^j})\).
Take \(P\) squarefree and positive with prime factors
\(5\bmod8\), different from \(\pm1\bmod9\), each a
quadratic residue at every other one. Allow \(P=1\).
Write \(F_{\pm,P}=L_\infty(\sqrt{\pm3P})\). For a fixed
finite set \(S\) of rational primes let \(A_S(F)\) be
the union of \(\mathcal O_H[S^{-1}]\) over finite
subfields \(H\) of \(F\).
\end{definition}

\begin{restated}{th:fields85}
One has \(\operatorname{rank}E_6(H)=1\) for every finite
subfield \(H\) of every \(F_{\pm,P}\). For each fixed \(S\)
the following statements hold simultaneously for every
unital subring \(R\subseteq A_S(F_{\pm,P})\).
\begin{enumerate}
\item For each arity \(m\), one integer polynomial with four
witnesses defines \((R\cap\Q)^m\) in \(R^m\). Rational
inputs admit witnesses in \(R\cap\Q\).
\item With the five-witness input of Theorem~315.3 of~\cite{Full56},
one integer polynomial with eight witnesses represents each
computably enumerable subset of \(\mathbb N\) at nonnegative
integer inputs.
\item Using only the published ten-variable source of
\cite[Theorem~1.1(ii)]{Sun21} in place of that input,
thirteen witnesses suffice if \(S=\varnothing\), and
sixteen suffice for any finite \(S\).
\end{enumerate}
The constructions are effective and independent of the
sign, \(P\), the layer and the subring. In the two
representation statements affirmative inputs admit ordinary
integer witnesses.
\end{restated}

Figure~\ref{fig:rank85} shows the two rank calculations.
For \(P=1\) the second is the rank of \(E_2\), since
\(18=3^2\cdot2\). On \(E_6\), the rational point \((12,36)\)
has tangent slope \((3\cdot144-36)/72=11/2\), hence its
double has abscissa \(121/4-24=25/4\).
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=2em,row sep=1.6em]
 & E_6(L_j(\sqrt{\pm3P}))\otimes\Q &\\
 E_6(L_j)\otimes\Q\arrow[ur,"+"]
 && E_{2P}(L_j)\otimes\Q\arrow[ul,"-"']
\end{tikzcd}
\caption{The invariant and anti-invariant summands over the
real layer \(L_j\) have dimensions one and zero.}
\label{fig:rank85}
\end{figure}
\section[Eight witnesses in the full cyclotomic tower]{A single rank-one curve over the full cyclotomic tower at three}
\label{sec:fields85}

The elliptic construction of Section~431 of~\cite{Full56}
can descend directly from the full cyclotomic tower at three
to the rationals. Passing first to the real subfield as in
Corollary~451.4 of~\cite{Full56} costs extra witnesses. We use
\(E_6\) in place of \(E_5\), where
\[
                         E_n:\quad y^2=x^3-n^2x .
\]
The twist of \(E_6\) by \(-3\) is isomorphic to \(E_2\).
We prove the two required ranks over the real layers by
a common calculation at two. The same calculation gives an
infinite family of other quadratic extensions of the tower.

Write \(L_\infty=\bigcup_{j\ge0}\Q(\zeta_{3^{j+1}}+
\zeta_{3^{j+1}}^{-1})\). Let \(P\) run over squarefree
products of primes \(p\) satisfying
\begin{equation}\label{eq:primes85}
 p\equiv5\bmod8,\qquad p\not\equiv\pm1\bmod9,\qquad
 \left(\frac{p}{p'}\right)=1\quad(p\ne p',\ p,p'\mid P).
\end{equation}
Include \(P=1\). For either sign put
\[
                   F_{\pm,P}=L_\infty(\sqrt{\pm3P}).
\]
For a finite set of rational primes \(S\), possibly empty,
write \(A_S(F)\) for the union of the localised integer
rings of finite subfields of \(F\).

\begin{theorem}\label{th:fields85}
One has \(\operatorname{rank}E_6(H)=1\) for every finite
subfield \(H\) of every \(F_{\pm,P}\). For each fixed \(S\)
the following statements hold simultaneously for every
unital subring \(R\subseteq A_S(F_{\pm,P})\).
\begin{enumerate}
\item For each arity \(m\), one integer polynomial with four
witnesses defines \((R\cap\Q)^m\) in \(R^m\). Rational
inputs admit witnesses in \(R\cap\Q\).
\item With the five-witness input of Theorem~315.3 of~\cite{Full56},
one integer polynomial with eight witnesses represents each
computably enumerable subset of \(\mathbb N\) at nonnegative
integer inputs.
\item Using only the published ten-variable source of
\cite[Theorem~1.1(ii)]{Sun21} in place of that input,
thirteen witnesses suffice if \(S=\varnothing\), and
sixteen suffice for any finite \(S\).
\end{enumerate}
The constructions are effective and independent of the
sign, \(P\), the layer and the subring. In the two
representation statements affirmative inputs admit ordinary
integer witnesses.
\end{theorem}

In particular \(F_{-,1}=\bigcup_{a\ge1}\Q(\zeta_{3^a})\).
Part (ii) lowers the nine witnesses of
Corollary~451.4 of~\cite{Full56}(i) and the ten in part (iii)
there to eight on this tower, without requiring any prime
to be inverted. It retains the dependence of
Theorem~315.3 of~\cite{Full56} on the preprint~\cite{SX}.
Neither the rank statement nor parts (i) and (iii) require
that preprint.

\subsection{Two ranks over odd degree fields}

\begin{lemma}\label{lem:rank85}
Let \(P\) satisfy the conditions modulo eight and the
pairwise symbol conditions of \eqref{eq:primes85}.
Let \(K\) be totally real of odd degree, with odd narrow
class number, with two inert and with a unique prime over
each rational prime dividing \(3P\). Then
\[
                \operatorname{rank}E_6(K)=1,\qquad
                \operatorname{rank}E_{2P}(K)=0.
\]
No normality of \(K\) is assumed.
\end{lemma}

\begin{proof}
The ordinary class number is odd and units have all
signatures, by the exact sequence comparing the ordinary
and narrow class groups. Thus totally positive units are
squares by the unit theorem. A unit which is a square
modulo four at the unique dyadic place is also a square.
Indeed one can lift the local square root modulo four.
For such a unit \(\epsilon\) and a lift \(b\), the element
\((b+\sqrt\epsilon)/2\) satisfies a monic integral quadratic
of unit discriminant. A nonsquare would give a quadratic
extension unramified at every finite prime, contrary to
odd narrow class number, as in Lemma~380.3 of~\cite{Full56}.

Take \(n=6\) or \(2P\). Use full two-descent with the
two square classes \(x,x-n\), as in the proof of
Lemma~372.2 of~\cite{Full56}. The third class \(x+n\) is their
product. The descent map on \(E_n(K)/2E_n(K)\) is injective.
For a point other than the identity and the three points
of order two, each of the three factors has even order
away from \(2n\). Indeed at a pole the orders agree, and
away from poles at most one factor vanishes in the residue
field. The product is a square. Since each prime dividing
\(2n\) has one extension and its ramification index is
odd, one may remove the odd orders of a factor by dividing
by a squarefree positive divisor of \(2n\). Odd class
number then leaves a global unit times a square. For
\(x+n\) this unit is totally positive since every real
value of \(x\) lies in \([-n,0]\cup[n,\infty)\).

For \(x\) we show that this unit is a square up to sign.
Write \(r=v_2(x)\) at the unique dyadic place, with
\(v_2(2)=1\). If \(r<1\), the identity
\[
                    (y/x)^2=x(1-(n/x)^2)
\]
shows that \(r\) is even and \(2^{-r}x\) is a square
unit modulo four. If \(r>1\), use
\((y/n)^2=-x(1-(x/n)^2)\) for the same conclusion with
\(-x\). If \(r=1\), write \(x=2z,\ n=2d\).
Both \(z,d\) are units. The sum of the orders of \(z-d\)
and \(z+d\) is odd since the three factors have square
product. Thus both orders are positive, and their minimum
is one by subtraction. The larger is at least two, giving
\(z\equiv\pm d\bmod4\). In all cases the dyadic unit part
of \(x\) is a square modulo four up to sign, since every
odd rational integer is \(1\) or \(-1\) modulo four.
Removing the chosen rational divisor and a global square
preserves this property. The unit criterion proves the claim.
In particular the two descent classes have representatives
in the group generated by \(-1\) and the primes of \(2n\).

Translate by rational two-torsion so that the first class
is positive and has even dyadic order. These two conditions
are independent. Indeed the first classes of \((0,0)\)
and \((n,0)\) are \(-1\) and \(n\), respectively.
Hence precisely one class per coset of the image of
two-torsion is normalised in this way. The normalised
classes form a subgroup of size \(2^{\operatorname{rank}E_n(K)}\),
since the indicated torsion images are independent and the
curve has full rational two-torsion. Apart from the identity
we can work with \(x>n\) at every embedding. Both rational
class representatives are then positive.

For \(n=6\) the first class is \(1\) or \(3\).
If \(r\le0\) it is \(1\), and the second is \(1\) or
\(3\). If \(r\ge2\) the first class is \(3\), and
the second is \(2\) or \(6\). Here \(1\) and \(-1\)
are distinct modulo unit squares modulo four, because
a square root of \(-1\) would reduce to one modulo two
and would square to one modulo four. The pair \((3,2)\)
is impossible. At the prime above three put \(e=v(3)\),
which is odd. The odd order of \(x\) and the even order
of \(x-6\) force \(v(x)=e\), \(v(x-6)>e\). Thus \(x/3\)
reduces to two, a nonsquare in the odd degree residue
extension, whereas \(x/3\) is a square. There remain
at most three normalised pairs, so the subgroup has
order at most two. The rational point \((12,36)\) has
infinite order, since its double has abscissa \(25/4\)
and Nagell--Lutz applies over \(\Q\). This gives rank one.

For \(n=2P\), each positive odd representative is a
product of primes which are \(1\bmod4\). Thus \(r\ge2\)
is impossible by the negative sign in the dyadic test
for \(x\). It follows that \(r\le0\) and the two classes
are represented by positive divisors of \(P\). At a
prime over \(p\mid P\) write \(e=v(p)\), again odd.
If \(v(x)>e\), the odd order of \(x-n\) makes its
representative divisible by \(p\). Thus \((x-n)/p\)
has a square residue by the pairwise symbol conditions.
Its residue is \(-n/p\), a nonsquare since \(p\equiv5\bmod8\)
and the residue extension has odd degree. If \(v(x)=e\),
at least one of \(x-n,x+n\) has order greater than \(e\),
as otherwise the product would have odd order. Now
\(x/p\) has a square residue but reduces to \(\pm n/p\),
again impossible. Therefore \(v(x)<e\), so both orders
are even by the square product. Neither representative
can contain \(p\). Doing this for every prime of \(P\)
leaves just \((1,1)\), including when \(P=1\).
\end{proof}

\subsection{The common curve and the transfer}

\begin{proof}[Proof of Theorem~\ref{th:fields85}]
The real layer \(L_j\) of Section~380 of~\cite{Full56}
has odd narrow class number by Lemma~380.3 of~\cite{Full56}.
Two is inert and three is totally ramified. A prime
\(p\mid P\) is inert by \(v_3(p^2-1)=1\) and successive
cubing, as in Corollary~394.2 of~\cite{Full56}. Thus
Lemma~\ref{lem:rank85} applies to every layer.
There are products \(P\) with arbitrarily many prime factors.
To add a prime, prescribe \(5\bmod8\), \(2\bmod9\)
and one modulo every old prime, and use Dirichlet's
theorem and quadratic reciprocity.

For either \(d=3P\) or \(d=-3P\), the rational square
class is nontrivial over \(L_j\) by odd degree.
The \(d\)-twist of \(E_6\) is \(E_{18P}\), isomorphic
to \(E_{2P}\) by scaling with three. The two eigenspaces
of the involution on the rationalised Mordell--Weil group
over \(L_j(\sqrt d)\) identify with the groups over \(L_j\)
of \(E_6\) and of this twist, respectively. For the
negative eigenspace use the twist isomorphism, which
changes sign under the involution. The ranks therefore
add to one. Every finite subfield lies in some such
layer, and already the rational group has rank one.
This proves the rank statement. In the case \(P=1\)
the full tower is obtained by adjoining \(\sqrt{-3}\),
since this supplies the third roots of unity and the
real subfield has index two.

Apply the transfer proved in Section~431 of~\cite{Full56}
to \(y^2=x^3-36x\). We explain why its proof applies
uniformly to the present unbounded degrees, including
the nonreal fields. For each finite tuple work in a
layer \(L_j(\sqrt d)\). This is totally real or CM.
The rank condition \cite[(1241)]{Full56} has just been proved.
For two different primes \(q_1,q_2>3\) outside \(S\)
the curve has good reduction. The argument with torsion
in the two reduction kernels therefore forces rationality
of each of the reciprocal abscissas used there.

The only further use of the field bound in that transfer
is to provide the mass estimate and the large translation.
Use Lemma~451.3 of~\cite{Full56} with \(q=q_1q_2\) and
\(\ell=5\). Every ramification index divides \(2\cdot3^j\)
since the layers are Galois. That lemma does not use
the Pell coefficient or its local conditions. Its proof
applies unchanged to a totally real layer with the identity
in place of complex conjugation. Taking a power of the
multiplier gives for any required constant \(C\)
\[
 \mu_S(M_0)>C(1+\textstyle\sum h_0(b_i))
                 \qquad(\mathbf b\in A_S(F_{\pm,P})^m).
\]
Also \(h_0(M_0)\ge\mu_S(M_0)\). These inequalities
are uniform in the two signs and the whole family.
Consequently the four witnesses of \cite[(1131)]{Full56}
and the five-variable elimination in
Section~431 of~\cite{Full56} give parts (i) and (ii)
with no further change. In particular ordinary integer
lifts suffice for the second part.

We give the modification for the published source in
part (iii). More generally, let a source over
\(R_S=\Z[S^{-1}]\) have \(h\) witnesses, with ordinary
integer lifts at positive inputs. Allow an extra nonzero
polynomial condition. After the degree preparation of
Theorem~388.2 of~\cite{Full56}, use its monic root \(w=dt_0\)
for the last coordinate and write \(I\) for the nonzero
test after clearing powers of the leading coefficient
\(d=d(e)\ne0\). Here \(d\) denotes the input coefficient,
independently of the radicand above. In the construction
of Section~431 of~\cite{Full56} replace \(B\) throughout
\cite[(1131)]{Full56} and its defining expressions by
\(I B_0\), keeping \(B_0\) visible and taking the
large translation on the visible tuple only.
Indeed \(B=0\) would force
\[
                G(A+w/d)=0,\qquad dA+w=-d/c_i
\]
for one of the two factors, impossible at a prime
of \(c_i>1\) outside \(S\), since \(c_i\) is coprime
to \(d\). This holds before recovering \(w\) in the
layer. The fixed polynomial \(I\) in \(w\) and the
remaining variables only changes the effective constant
in the height bound for the quotient and signed roots.
After recovery one has \(I\ne0\) and the previous
digit argument applies. In the forward direction
choose \(b_0\) in Lemma~388.4 of~\cite{Full56}, applied to
the new curve as in Section~431 of~\cite{Full56}, divisible
also by \(MI\). Then \(B_0=s b_0/(MI)\) is integral
in the scaling step. Thus the count is \(h-1+4=h+3\).

For \(S=\varnothing\) take \(h=10\) with the last
coordinate required to be nonzero in
\cite[Theorem~1.1(ii), (1.4)]{Sun21}. For nonempty \(S\)
add the three variables of Lemma~21.2 of~\cite{Full56} to enforce
ordinary integrality of the ten arguments of this source
over \(R_S\). Combine the two equations by a sum of
squares over \(\Q\), keeping the nonzero condition separate.
The lemma provides ordinary integer lifts of the three
new variables. This gives \(h=13\). In both cases apply
the construction to the padded enumerable set first and
carry the nonzero test through the unimodular change of
variables as in Corollary~20.3 of~\cite{Full56}. This proves
part (iii).
\end{proof}

\begin{example}
One can take \(P=5\cdot29\cdot149\cdot709=15317945\),
or any subproduct. The finite checks in
\path{verification85/fields85.py} verify the pairwise
residues, the orders modulo sign through conductor \(3^9\),
and the dyadic calculation in the inert cubic order
\(\Z[z]/(z^3-3z+1)\) modulo four and eight.
They also give \(2(12,36)=(25/4,-35/8)\) on \(E_6\).
The rank conclusions use the preceding descent.
\end{example}

\begin{corollary}\label{cor:oddfields85}
For the same \(S\) the very same polynomials in
Theorem~\ref{th:fields85} apply to all unital subrings
of \(\mathcal O_{K(\sqrt{\pm3P})}[S^{-1}]\) with \(K,P\)
as in Lemma~\ref{lem:rank85}, provided no ramification
index in \(K\) over \(S\) is divisible by five.
In particular the unlocalised assertion requires neither
normality of \(K\) nor any congruence modulo nine.
\end{corollary}
\begin{proof}
The ranks add in the same quadratic step. The ambient field
is totally real or CM, and its indices over \(K\) are at
most two, so the same multiplier with exponent five works.
The two reduction kernels only require equality of ranks
between \(\Q\) and the ambient field, as proved in
Section~431 of~\cite{Full56}. No restriction on the normal
closure is needed.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{Full56} T. Zhu.
\emph{Fixed and varying denominators in Diophantine equations}.
Accompanying research manuscript, version 85, December 2026.
\bibitem{DPR} M. Davis, H. Putnam and J. Robinson.
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations}.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\bibitem{Mat} Yu. V. Matiyasevich.
\href{https://doi.org/10.1070/IM1971v005n01ABEH001004}{Diophantine representation of enumerable predicates}.
\emph{Math. USSR-Izv.} \textbf{5} (1971), 1--28.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{Sun21} Z.-W. Sun.
\href{https://arxiv.org/abs/1704.03504}{Further results on Hilbert's Tenth Problem}.
\emph{Sci. China Math.} \textbf{64} (2021), 281--306.
\bibitem{KP22} P. Koymans and C. Pagano.
\href{https://arxiv.org/abs/2412.01768}{Hilbert's tenth problem via additive combinatorics}.
arXiv:2412.01768, Theorems 1.1 and 1.2.
\end{thebibliography}
\endgroup
\end{document}